\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The dispersive order does not imply the expectile dispersive order}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}

\newcommand{\EE}{\mathrm E}
\newcommand{\PP}{\mathrm P}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\disp}{\le_{\mathrm{disp}}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Dispersive order and expectiles]{The dispersive order does not imply the expectile dispersive order}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
The expectile $e_X(u)$ of a random variable is an asymmetric version of its mean, just as the quantile is an
asymmetric version of the median. In the expectile dispersive order of Eberl and Klar all differences
$e_X(v)-e_X(u)$ with $0<u<v<1$ are compared. They asked whether it follows from the dispersive order, in which all
differences of quantiles are compared, and proved the inequality for $u\le 1/2\le v$. We show that it can fail for
every other pair of levels, already for variables with three values, and also for variables with densities. We find
the exact loss: if $Y$ is more dispersed than $X$ and $u<v<1/2$, then the difference for $Y$ is at least $v/(1-v)$
times the difference for $X$, and this factor is best possible. If at least one of the two variables has a log-concave
density, then the dispersive order does imply the expectile dispersive order.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Expectiles}
All random variables in this paper have a finite mean and are not constant. Write $s_+=\max(s,0)$. The
\emph{expectile} $e_X(u)$ of $X$ at the level $u$, $0<u<1$, is the number $t$ with
\begin{equation}\label{eq:def}
u\,\EE(X-t)_+=(1-u)\,\EE(t-X)_+ .
\end{equation}
There is exactly one such $t$, because the left side minus the right side is continuous and strictly decreasing in
$t$ and takes both signs. It grows strictly with $u$. Expectiles were introduced by Newey and Powell \cite{NP}. For
$u=1/2$ equation \eqref{eq:def} says that $t$ is the mean. For other levels $t$ is a balance point with different
weights: the values above $t$ pull with weight $u$, the values below $t$ with weight $1-u$.

A tiny example: let $X$ be $0$ or $1$ with probability $1/2$ each. For $0\le t\le 1$ equation \eqref{eq:def} reads
$u(1-t)=(1-u)t$, so $e_X(u)=u$. The quantiles of $X$ take only the values $0$ and $1$, but the expectiles run
through all numbers between them.

\subsection{The question}
Let $F_X^{-1}(p)=\inf\{x:\PP(X\le x)\ge p\}$ be the quantile function of $X$. The variable $X$ is smaller than $Y$
in the \emph{dispersive order}, $X\disp Y$, if
\begin{equation}\label{eq:disp}
F_X^{-1}(v)-F_X^{-1}(u)\le F_Y^{-1}(v)-F_Y^{-1}(u)\qquad\text{for all }0<u<v<1 .
\end{equation}
It says that $Y$ is more spread out than $X$ at every place; see Bickel and Lehmann \cite{BL} and Section 3.B of
\cite{SS}. Eberl and Klar \cite[Definition 7]{EK} replaced the quantiles by expectiles. In their \emph{expectile
dispersive order} the condition is
\begin{equation}\label{eq:edisp}
e_X(v)-e_X(u)\le e_Y(v)-e_Y(u)\qquad\text{for all }0<u<v<1 ,
\end{equation}
and in the \emph{weak} version it is required only for $u\le\frac12\le v$. They proved that the weak version is the
same as the dilation order (their Theorem 9; one direction goes back to Bellini \cite{Be}). Since the dispersive order
implies the dilation order, it implies the weak version, which is their Corollary 11. Zeng, Zhuang and Hu \cite{ZZH}
also obtain the dilation order from differences of expectiles. Example 12 of \cite{EK} shows that \eqref{eq:edisp} does
not imply \eqref{eq:disp}. About the converse the authors write: ``It is an open question if the reverse direction
holds''.

\subsection{Results}
The answer is no. For $0<u<v<1$ let
\[
\varrho(u,v)=1\ \text{ if }u\le\tfrac12\le v,\qquad
\varrho(u,v)=\frac{v}{1-v}\ \text{ if }v<\tfrac12,\qquad
\varrho(u,v)=\frac{1-u}{u}\ \text{ if }u>\tfrac12 .
\]

\begin{theorem}\label{thm:main}
Let $0<u<v<1$.
\begin{enumerate}
\item[(a)] If $X\disp Y$, then $e_Y(v)-e_Y(u)\ge\varrho(u,v)\,\bigl(e_X(v)-e_X(u)\bigr)$.
\item[(b)] The factor is best possible: for every $r>\varrho(u,v)$ there are $X\disp Y$ with
$e_Y(v)-e_Y(u)<r\,\bigl(e_X(v)-e_X(u)\bigr)$. One can choose them with three values each, and also with densities that
are positive on a bounded interval and zero outside.
\end{enumerate}
\end{theorem}

In particular the range $e(v)-e(u)$ respects the dispersive order for all $X$ and $Y$ if and only if
$u\le\frac12\le v$. The ``if'' part is Corollary 11 of \cite{EK}; new are the other pairs of levels. The ranges
$e(1-u)-e(u)$, $u<\frac12$, which \cite{EK} uses as measures of dispersion, are not affected. Eberl and Klar assume that
the variables have no atoms and that their supports are intervals; the variables with densities in (b) satisfy this.
Sections \ref{sec:three} and \ref{sec:dens} have examples to check by hand, with three values and with explicit densities.

The dispersive order does imply the expectile dispersive order if one of the two variables is well behaved.

\begin{theorem}\label{thm:pos}
Let $X\disp Y$ have continuous distribution functions that are strictly increasing on open intervals which carry the
laws. Suppose that for $Z=X$ or for $Z=Y$ the mean $\EE(t-Z\mid Z\le t)$ does not decrease when $t$ grows in the interval
of $Z$, and that for $Z=X$ or for $Z=Y$ the mean $\EE(Z-t\mid Z>t)$ does not increase. Then \eqref{eq:edisp} holds. Both
conditions are satisfied if at least one of $X$ and $Y$ has a log-concave density. In this case \eqref{eq:edisp} follows from $X\disp Y$ without
any assumption on the distribution function of the other variable.
\end{theorem}

The second mean is the mean residual life. Normal, uniform, exponential and logistic laws have log-concave densities.

\section{An example with three values}\label{sec:three}

Let $X$ take the values $-1,0,4$ and $Y$ the values $-1,0,5$, both with the probabilities $\frac1{10},\frac8{10},
\frac1{10}$. The quantile functions agree at $p\le\frac9{10}$, and for $p>\frac9{10}$ the one of $Y$ is larger by $1$.
So $F_Y^{-1}-F_X^{-1}$ does not decrease, which is \eqref{eq:disp}. We compute the expectiles at the levels
$\frac16$ and $\frac15$. Multiply \eqref{eq:def} by $10$ and divide by $1-u$; the quotient $u/(1-u)$ is $\frac15$ for
$u=\frac16$ and $\frac14$ for $u=\frac15$.
\begin{itemize}
\item $e_X(\frac16)$: for $-1\le t\le0$ the equation is $\frac15\bigl(8(-t)+(4-t)\bigr)=t+1$, so $4-9t=5t+5$ and
$t=-\frac1{14}$.
\item $e_X(\frac15)=0$: at $t=0$ the equation is $\frac14\cdot4=1$.
\item $e_Y(\frac16)=0$: at $t=0$ the equation is $\frac15\cdot5=1$.
\item $e_Y(\frac15)$: for $0\le t\le5$ the equation is $\frac14(5-t)=8t+(t+1)$, so $5-t=36t+4$ and $t=\frac1{37}$.
\end{itemize}
Between the two levels the expectile of $X$ moves by $\frac1{14}$ and the expectile of $Y$ only by $\frac1{37}$,
although $Y$ is more dispersed.

The reason is the heavy value $0$. Below the level $\frac12$ a value counts with weight $u$ as long as it is above the
expectile, and with the larger weight $1-u$ as soon as it is below. When the expectile passes a heavy value, the total
weight jumps up, and from then on the expectile moves more slowly. For $Y$ this happens at the level $\frac16$, for $X$
only at the level $\frac15$. In the language of Theorem \ref{thm:pos}: the mean
$\EE(t-X\mid X\le t)$ falls from $1$ to $\frac19$ when $t$ passes $0$.

\section{Proof of Theorem \ref{thm:main}}

\subsection{Reflection}
By \eqref{eq:def}, $e_{-X}(u)=-e_X(1-u)$. If $X\disp Y$, then $-X\disp-Y$, because $F_{-X}^{-1}(p)$ is minus the right
limit of $F_X^{-1}$ at $1-p$ and \eqref{eq:disp} passes to right limits. Moreover $\varrho(1-v,1-u)=\varrho(u,v)$. So
both parts for $u>\frac12$ follow from the case $v<\frac12$, applied to $-X$, $-Y$ and the levels $1-v<1-u$.

\subsection{Levels on both sides of one half}
Let $X\disp Y$. We show that
\begin{equation}\label{eq:shift}
e_Y(w)-e_X(w)\ge\EE Y-\EE X\ \text{ if }w\ge\tfrac12,\qquad e_Y(w)-e_X(w)\le\EE Y-\EE X\ \text{ if }w\le\tfrac12 .
\end{equation}
This gives (a) for $u\le\frac12\le v$. For the variables considered in \cite{EK} it is contained in their Theorem 9. Let $U$ be
uniform on $(0,1)$. We may take $X=F_X^{-1}(U)$ and $Y=F_Y^{-1}(U)$. Then $D=Y-X$ is a nondecreasing function of $U$ by
\eqref{eq:disp}. Let $d=\EE D$. Put $\ell(s)=ws$ and $\lambda(s)=w$ for $s\ge0$, and $\ell(s)=(1-w)s$ and
$\lambda(s)=1-w$ for $s<0$, so that $t=e_X(w)$ is the zero of the decreasing function $t\mapsto\EE\,\ell(X-t)$. If
$w\ge\frac12$, then $\ell$ is convex and $\ell(s+h)\ge\ell(s)+\lambda(s)h$ for all $s$ and $h$. With $s=X-t$ and
$h=D-d$ we get
\[
\EE\,\ell\bigl(Y-(t+d)\bigr)\ge\EE\,\ell(X-t)+\EE\bigl[\lambda(X-t)(D-d)\bigr]=\Cov\bigl(\lambda(X-t),D\bigr)\ge0 ,
\]
since $\lambda(X-t)$ and $D$ are both nondecreasing functions of $U$. Hence $e_Y(w)\ge t+d$. If $w\le\frac12$, then
$\ell$ is concave, $\lambda(X-t)$ is a nonincreasing function of $U$, and both inequalities are reversed.

\subsection{Levels below one half}
Let $u<v<\frac12$ and $X\disp Y$. Consider $G_X(t)=v\,\EE(X-t)_+-(1-v)\,\EE(t-X)_+$, whose zero is $e_X(v)$. When
$t$ grows by $h>0$, the term under the expectation falls for every value of $X$ by at least $vh$ and at most
$(1-v)h$, because $v<1-v$. Therefore
\begin{equation}\label{eq:slope}
v\,\bigl(e_X(v)-e_X(u)\bigr)\le G_X\bigl(e_X(u)\bigr)\le(1-v)\,\bigl(e_X(v)-e_X(u)\bigr) .
\end{equation}
At $t=e_X(u)$ put $P=\EE(X-t)_+$. Then $\EE(t-X)_+=\frac{u}{1-u}P$ by \eqref{eq:def}, and the difference of these two
means is $\EE X-t$. So $P=\frac{1-u}{1-2u}(\EE X-t)$ and
\begin{equation}\label{eq:G}
G_X\bigl(e_X(u)\bigr)=P\,\Bigl(v-\frac{(1-v)u}{1-u}\Bigr)=\frac{v-u}{1-u}\,P=\frac{v-u}{1-2u}\,\bigl(\EE X-e_X(u)\bigr) .
\end{equation}
The same holds for $Y$. By \eqref{eq:shift} with $w=u$ we have $\EE Y-e_Y(u)\ge\EE X-e_X(u)$, and so \eqref{eq:G}
gives $G_Y(e_Y(u))\ge G_X(e_X(u))$. Together with the left part of \eqref{eq:slope} for $X$ and the right part for $Y$,
\[
e_Y(v)-e_Y(u)\ge\frac{G_Y(e_Y(u))}{1-v}\ge\frac{G_X(e_X(u))}{1-v}\ge\frac{v}{1-v}\,\bigl(e_X(v)-e_X(u)\bigr) .
\]
This proves (a).

\subsection{The factor is best possible}
If $u\le\frac12\le v$, take $Y=X$. Let $v<\frac12$, $0<q<\frac12$, and
\begin{equation}\label{eq:family}
\begin{gathered}
\PP(X=-1)=\PP(Y=-1)=q,\quad \PP(X=0)=\PP(Y=0)=1-2q,\quad \PP(X=b)=\PP(Y=c)=q,\\
b=\frac{1-v}{v}<c=\frac{1-u}{u} .
\end{gathered}
\end{equation}
As in Section \ref{sec:three} we see that $X\disp Y$. For $X$ at the level $v$
both sides of \eqref{eq:def} at $t=0$ are $(1-v)q$, so $e_X(v)=0$. In the same way $e_Y(u)=0$. For $-1\le t\le0$ the
left side of \eqref{eq:def} minus the right side is, for $X$ at the level $u$,
\[
u\bigl[(1-2q)(-t)+q(b-t)\bigr]-(1-u)q(t+1)=-\frac{q(v-u)}{v}-t\,\bigl[u(1-2q)+q\bigr],
\]
because $ub-(1-u)=-(v-u)/v$. For $0\le t\le c$ it is, for $Y$ at the level $v$,
\[
vq(c-t)-(1-v)\bigl[(1-2q)t+q(t+1)\bigr]=\frac{q(v-u)}{u}-t\,\bigl[(1-v)(1-2q)+q\bigr],
\]
because $vc-(1-v)=(v-u)/u$. The zeros of the two linear functions lie in the two intervals, since $(v-u)/v<1$ and since the
left side of \eqref{eq:def} is $0$ at $t=c$. So
\begin{equation}\label{eq:two}
e_X(v)-e_X(u)=\frac{q(v-u)}{v\,[u(1-2q)+q]},\qquad e_Y(v)-e_Y(u)=\frac{q(v-u)}{u\,[(1-v)(1-2q)+q]} .
\end{equation}
For $q\to0$ the quotient of the second number by the first tends to $v/(1-v)$. This proves (b) for variables with three
values. The example of Section \ref{sec:three} is the case $u=\frac16$, $v=\frac15$, $q=\frac1{10}$.

For densities we use that expectiles depend continuously on the variable. Let $X$ and $X'$ be on the same probability
space, and let $m$ and $M$ be the minimum and the maximum of $u$ and $1-u$. Then
\begin{equation}\label{eq:lip}
|e_X(u)-e_{X'}(u)|\le\frac Mm\,\EE|X-X'| .
\end{equation}
Indeed, let $g$ and $g'$ be the left side of \eqref{eq:def} minus the right side, for $X$ and for $X'$. As in
\eqref{eq:slope}, both functions fall with slopes between $m$ and $M$, and $|g(t)-g'(t)|\le M\,\EE|X-X'|$ for every $t$. At
$t=e_X(u)$ we have $g(t)=0$, so $m\,|t-e_{X'}(u)|\le|g'(t)|\le M\,\EE|X-X'|$.

Let $X$ be as in \eqref{eq:family} and let $\varphi(x)=x$ for $x\le0$ and $\varphi(x)=\frac cb x$ for $x>0$. Then
$\varphi(X)$ has the law of $Y$, and $\varphi(x)-x$ does not decrease. For $0<\delta<1$ let $X_\delta$ be $X+\delta V$
with probability $1-\delta$ and $W$ with probability $\delta$, where $V$ is uniform on $(-1,1)$, $W$ is uniform on
$(-2,b+1)$, and all choices are independent. Put $Y_\delta=\varphi(X_\delta)$. Both variables have densities as required
in (b). Since $\varphi$ is continuous and strictly increasing, $F_{Y_\delta}^{-1}=\varphi(F_{X_\delta}^{-1})$, and hence
$X_\delta\disp Y_\delta$. For $\delta\to0$ we have $\EE|X_\delta-X|\to0$ and
$\EE|Y_\delta-\varphi(X)|\le\frac cb\,\EE|X_\delta-X|\to0$, so by \eqref{eq:lip} the four expectiles converge to those
of $X$ and $Y$, and a strict inequality between them stays true for small $\delta$. This proves (b). \qed

\section{An example with explicit densities}\label{sec:dens}

Let $X$ be uniform on $(-1,1)$ with probability $\frac8{10}$, uniform on $(-36,0)$ with
probability $\frac1{10}$, and uniform on $(0,116)$ with probability $\frac1{10}$. Let $Y=X$ if $X\le0$ and $Y=2X$ if
$X>0$. The densities are constant on the following intervals and zero outside.
\begin{center}
\begin{tabular}{lcccc}
\toprule
density of $X$ & $\frac1{360}$ on $(-36,-1)$ & $\frac{29}{72}$ on $(-1,0)$ & $\frac{93}{232}$ on $(0,1)$ & $\frac1{1160}$ on $(1,116)$\\[3pt]
density of $Y$ & $\frac1{360}$ on $(-36,-1)$ & $\frac{29}{72}$ on $(-1,0)$ & $\frac{93}{464}$ on $(0,2)$ & $\frac1{2320}$ on $(2,232)$\\
\bottomrule
\end{tabular}
\end{center}
Here $F_Y^{-1}-F_X^{-1}=\max(F_X^{-1},0)$ does not decrease, so $X\disp Y$. We compare the levels $u=\frac17$ and
$v=\frac14$.

\emph{Two expectiles are zero.} We have $\EE(X)_+=\frac8{10}\cdot\frac14+\frac1{10}\cdot58=6$ and
$\EE(-X)_+=\frac8{10}\cdot\frac14+\frac1{10}\cdot18=2$, hence $\EE(Y)_+=12$ and $\EE(-Y)_+=2$. Since
$\frac14\cdot6=\frac34\cdot2$ and $\frac17\cdot12=\frac67\cdot2$, we get $e_X(\frac14)=0$ and $e_Y(\frac17)=0$.

\emph{$e_X(\frac17)<-3$.} At $t=-3$ all values below $t$ are in the first interval, and
\[
\EE(t-X)_+=\frac{33^2}{2\cdot360}=\frac{121}{80},\qquad
\EE(X-t)_+=\EE X-t+\EE(t-X)_+=4+3+\frac{121}{80}=\frac{681}{80} .
\]
Now $\frac17\cdot681=\frac{681}7<\frac{726}7=\frac67\cdot121$. So at $t=-3$ the left side of \eqref{eq:def} is smaller
than the right side, and the expectile lies below $-3$.

\emph{$e_Y(\frac14)<3$.} At $t=3$ all values above $t$ are in the last interval, and
\[
\EE(Y-t)_+=\frac{229^2}{2\cdot2320}=\frac{52441}{4640},\qquad
\EE(t-Y)_+=\EE(Y-t)_+-(\EE Y-t)=\frac{52441}{4640}-7=\frac{19961}{4640} .
\]
Now $\frac14\cdot52441<\frac14\cdot59883=\frac34\cdot19961$. So the expectile lies below $3$.

Together, $e_X(\frac14)-e_X(\frac17)>3>e_Y(\frac14)-e_Y(\frac17)$, and \eqref{eq:edisp} fails. By the same formulas
$e_X(\frac17)=24\sqrt{19}-108$ and $e_Y(\frac14)=\sqrt{10565280}-3248$, so the two ranges are about $3.386$ and $2.428$.

\section{Proof of Theorem \ref{thm:pos}}

Let $Z$ have a distribution function $F$ that is continuous, and strictly increasing on an interval $(a,b)$ that carries
the law. Let $S(t)=\EE(t-Z)_+$ and $R(t)=\EE(Z-t)_+$. Then $S'=F$ and $R'=-(1-F)$. By \eqref{eq:def} the level that
belongs to $t$ is $u=S/(R+S)$, with the derivative $\bigl(FR+(1-F)S\bigr)/(R+S)^2>0$. So $e_Z$ is continuously
differentiable. At $t=e_Z(u)$ we have $S=u(R+S)$ and $R=(1-u)(R+S)$, and therefore
\begin{equation}\label{eq:deriv}
e_Z'(u)=\frac{R+S}{(1-u)F+u(1-F)}=\frac{S}{u\,W(p)}=\frac{R}{(1-u)\,W(p)},\qquad p=F(t),\quad W(p)=u+(1-2u)p .
\end{equation}
Define
\[
\sigma_Z(p)=\int_0^p\bigl(F_Z^{-1}(p)-F_Z^{-1}(r)\bigr)\,dr,\qquad \tau_Z(p)=\int_p^1\bigl(F_Z^{-1}(r)-F_Z^{-1}(p)\bigr)\,dr ,
\]
so that $S(t)=\sigma_Z(p)$ and $R(t)=\tau_Z(p)$ for $p=F(t)$. The function $\sigma_Z$ is nondecreasing and $\tau_Z$ is
nonincreasing. If $X\disp Y$, then \eqref{eq:disp} gives $\sigma_X\le\sigma_Y$ and $\tau_X\le\tau_Y$ on $(0,1)$. Since
$\EE(t-Z\mid Z\le t)=\sigma_Z(p)/p$, the first condition of the theorem says that $\sigma_Z(p)/p$ is nondecreasing.

We show $e_Y'(u)\ge e_X'(u)$ for all $u\ne\frac12$. Integration then gives \eqref{eq:edisp}. By reflection, which
exchanges the two conditions, it is enough to take $u<\frac12$. Then $W$ is increasing. Let $p_X=F_X(e_X(u))$ and
$p_Y=F_Y(e_Y(u))$.

If $p_Y\le p_X$, then $\tau_Y(p_Y)\ge\tau_X(p_Y)\ge\tau_X(p_X)$ and $W(p_Y)\le W(p_X)$, and the last expression in
\eqref{eq:deriv} shows $e_Y'(u)\ge e_X'(u)$. No condition is needed here.

If $p_Y>p_X$, let $Z$ be the variable for which the first condition holds. The function
$\sigma_Z(p)/W(p)=\bigl(\sigma_Z(p)/p\bigr)\cdot\bigl(p/W(p)\bigr)$ is nondecreasing, since $p/(u+(1-2u)p)$ is
increasing. If $Z=X$, then
\[
\frac{\sigma_Y(p_Y)}{W(p_Y)}\ge\frac{\sigma_X(p_Y)}{W(p_Y)}\ge\frac{\sigma_X(p_X)}{W(p_X)},
\qquad\text{and if }Z=Y,\qquad
\frac{\sigma_Y(p_Y)}{W(p_Y)}\ge\frac{\sigma_Y(p_X)}{W(p_X)}\ge\frac{\sigma_X(p_X)}{W(p_X)} .
\]
By the second expression in \eqref{eq:deriv} this is again $e_Y'(u)\ge e_X'(u)$.

Finally let $Z$ have a density $f$ that is log-concave and positive on $(a,b)$. For fixed $s>0$ the quotient
$f(t-s)/f(t)$ does not decrease when $t$ grows in $(a,b)$. Integration over $s>0$ shows that $F/f$ does not decrease, so
$F$ is log-concave on $(a,b)$. The same step with $F$ in place of $f$ shows that
$\EE(t-Z\mid Z\le t)=S(t)/F(t)=\int_0^\infty F(t-s)/F(t)\,ds$ does not decrease. The second condition follows by
reflection.

It remains to drop the assumption on the other variable in this case. Let $U$ be uniform on $(0,1)$. We may take $X=F_X^{-1}(U)$ and
$Y=F_Y^{-1}(U)$.

If $Y$ has a log-concave density, then $F_Y^{-1}$ is continuous and strictly increasing. By \eqref{eq:disp} $F_X^{-1}$ is continuous. For
$n\ge2$ let $X_n=(1-\frac1n)X+\frac1nY$. Its quantile function $(1-\frac1n)F_X^{-1}+\frac1nF_Y^{-1}$ is continuous and strictly increasing, so
$X_n$ and $Y$ satisfy the assumptions of the theorem, and \eqref{eq:disp} gives $X_n\disp Y$. So \eqref{eq:edisp} holds for $X_n$ and $Y$. Since
$\EE|X_n-X|=\frac1n\EE|Y-X|\to0$, it holds for $X$ and $Y$ by \eqref{eq:lip}.

If $X$ has a log-concave density, let $D=F_Y^{-1}-F_X^{-1}$. This function is nondecreasing and integrable on $(0,1)$. For $n\ge2$ and $0<p<1$ let
\[
D_n(p)=n\int_0^{1/n}D\bigl((1-\tfrac1n)p+s\bigr)\,ds .
\]
The function $D_n$ is nondecreasing and continuous, and $\int_0^1|D_n|\,dp\le2\int_0^1|D|\,dp$. The map $D\mapsto D_n$ is linear, and for functions
that are continuous on $[0,1]$ the $D_n$ converge uniformly to $D$. Since these functions are dense in $L^1(0,1)$, we get $\int_0^1|D_n-D|\,dp\to0$.
The variable $Y_n=X+D_n(U)$ has the continuous and strictly increasing quantile function $F_X^{-1}+D_n$, so $X\disp Y_n$, and \eqref{eq:edisp}
holds for $X$ and $Y_n$. Since $\EE|Y_n-Y|\to0$, it holds for $X$ and $Y$ by \eqref{eq:lip}. \qed

\subsection*{Programs}
The proofs do not use a computer. The program \file{verify.py} checks the two examples and formula \eqref{eq:two} in
exact rational numbers, and tests Theorem \ref{thm:main}(a) on random laws with at most six values. The program
\file{second\_check.py} shares no code with it. It describes laws by the derivative of the quantile function, calculates
with floating point numbers, and tests both theorems on random pairs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}